\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.86in,vmargin=0.83in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp power rounding and transversals in graphs of bounded modular width},pdfauthor={Sarvesh Kapre}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\begin{center}
{\LARGE\bfseries Sharp power rounding and transversals\\[2pt]in graphs of bounded modular width\par}
\vspace{7pt}
Sarvesh Kapre \quad December 15, 2026
\end{center}
\begin{abstract}
How often can each item be chosen if every selected set must have weight
strictly less than one? For $r\ge2$ items with weights $w_j\in[0,1)$ the
largest uniform exponent guaranteeing selection probabilities at least
$1-w_j^p$ is $p=\log_2(r/(r-1))$. We give a finite construction, an
equivalent sharp inequality for partitions and a Lean proof. Applied at
each substitution in a graph of modular width at most $r$, it bounds the
minimum size $\tau$ of a set meeting all maximal independent sets in
terms of their minimum size $i$ and the graph order $N$ by
\[
  \tau i^p\le N,\qquad i\tau^p\le N.
\]
The first exponent is asymptotically best possible even for graphs.
The optimal exponent in the second inequality lies between $p$ and
$(2+o(1))p$. Exact finite computations and matching constructions give
both optimal graph exponents through width nine.
\end{abstract}

\section{A partition inequality}

Let $V$ have $r\ge2$ elements. Write $w(S)=\sum_{j\in S}w_j$ and
\[
                 d_r=\log_2\frac r{r-1}.
\]
The distinction between weight below one and weight at most one
matters even for two items.

\begin{theorem}[Packing]\label{thm:pack}
For $0\le w_j<1$ there is a random subset $S\subseteq V$, with a
finite distribution, such that
\[
       w(S)<1\quad\hbox{always}, \qquad
       \Pr(j\in S)\ge 1-w_j^{d_r}\quad(j\in V).
\]
The exponent cannot be increased.
\end{theorem}

\begin{theorem}[Partitions]\label{thm:cross}
Let $a_j,b_j\ge0$ and $I,T>0$. Suppose each $S\subseteq V$ satisfies
\[
          a(S)\ge I \quad\hbox{or}\quad b(V\setminus S)\ge T.
          \tag{1}
\]
Then with $p=d_r$,
\[
     I^p T\le\sum_j a_j^p b_j,\qquad
     I T^p\le\sum_j a_j b_j^p.                         \tag{2}
\]
Each exponent is optimal for (1).
\end{theorem}

\begin{proof}[Derivation of Theorem \ref{thm:cross} from Theorem \ref{thm:pack}]
Use $w_j=a_j/I$ when $a_j<I$ and $w_j=0$ otherwise. After drawing $S$,
remove every item with $a_j\ge I$. Now $a(S)<I$ and each item is
omitted with probability at most $(a_j/I)^p$. Taking expectations in the
second alternative of (1) proves the first bound. Interchange $a,I$ and
$b,T$ and complement the test set for the second.

For sharpness take $a_j=b_j=1$, $I=2$, $T=r-1$. Condition (1) holds,
so we must have $2^p(r-1)\le r$. Interchange the data for the other
bound. In the packing problem take all weights equal to $1/2$.
At most one item can be chosen, hence $r(1-2^{-p})\le1$.
\end{proof}

Conversely take the convex hull of indicators of complements of
feasible packed sets, plus the nonnegative orthant. If $(w_j^p)_j$
were outside it, strict separation would give a nonnegative cost
vector $b$ with $\sum_j w_j^p b_j<T=\min_{w(S)<1} b(V\setminus S)$.
This contradicts (2) with $a=w$ and $I=1$. Thus the first bound in
(2) alone implies the packing statement.

For a hypergraph on $V$, a fractional cover $x$ has nonnegative
coordinates and $x(e)\ge1$ on each edge. A transversal meets every
edge. When $0\le x_j\le1$, the vector $(x_j^{d_r})_j$ is in the convex
hull of transversal indicators. Indeed, use the packing theorem and
remove the unit coordinates as above. The complement of the resulting
set is a transversal, and its marginals are at most the required
ones. Increase each marginal separately by adding that vertex with
the appropriate conditional probability when absent. All pairs as
edges give the sharp example.

\paragraph{Context.}
The question about large maximal independent sets is the complementary
form of the Bollob\'as--Erd\H os--Tuza question about cliques
\cite{CH}. Davis \cite{Dold} gives a packing lemma with exponent $1/(4r)$
and a bound $\tau\le(N/i)^{4r+1}$ at bounded modular width. The proof
below retains the idea of reserving sets of small total weight. We
optimize the exponent and use both directions of (1). Davis also reports
linear lower bounds for unrestricted graphs \cite{Dnew}, in a separate
manuscript described there as awaiting independent review. Our claims
concern bounded arity and the quantitative cost of increasing it.
No step assumes the unrestricted result.

\section{The sharp packing argument}

In this section $p=d_r$, $L(z)=1-z^p$, $F(z)=zL(z)$ and
$G(z)=(1-z)z^p$. Put
\[
 a=\begin{cases}
      1/2&r=2,\\
      1/(2r-3)&3\le r\le9,\\
      1/(2r)&r\ge10 .
    \end{cases}
\]
In particular $ra\le1$, $(2r-3)a\le1$ and $r(1/2)^p=r-1$.

\begin{lemma}\label{lem:anchor}
For $z\in[0,1]$ we have $(r-1)F(z)\le G(a)$.
\end{lemma}
\begin{proof}
For $r\le9$, let $q=u/v$ and read $c$ from the table. Define
$b=(1-a)c/(r-1)$ and $s=b(1+q)/q$.
\[
\begin{array}{c|rrrrrrrr}
 r&2&3&4&5&6&7&8&9\\ \hline
 u&1&10&5&13&4&9&1&7\\
 v&1&17&12&40&15&40&5&40\\
 100c&50&52&51&53&55&58&59&62
\end{array}
\]
The three exact rational comparisons in each column are
\[
 (r/(r-1))^v\le2^u,\qquad c^v\le a^u,\qquad
             (1/(1+q))^v\le s^u.
\]
Thus $p\le q$, $c\le a^p$ and $(1+q)s^q\ge1$. If $z>b$,
the tangent to $z^{1+q}$ at $s$ gives
\[
 z^{1+q}\ge s^q((1+q)z-qs)=(1+q)s^q(z-b)\ge z-b.
\]
For $z\le b$ the last comparison $z^{1+q}\ge z-b$ is immediate.
Consequently $F(z)\le z-z^{1+q}\le b$.

For $r\ge10$, $(r-1)p\le1/\log 2<3/2$, with natural logarithms
unless a base is shown. Since $1-z^p\le-p\log z$ for $z>0$ and
$-z\log z\le1/e$, the left side is at most $5/9$. The case $z=0$
is immediate. The inequality $\log(r/10)\le r/10-1$ gives
$9\log(2r)\le(r-1)\log20$. Hence
$a^p\ge20^{-1/6}\ge3/5$, so $G(a)\ge(19/20)(3/5)>5/9$.
\end{proof}

\begin{lemma}\label{lem:shape}
If $a\le x\le1/2$ and $x\le z\le1$, then $(r-1)F(z)\le G(x)$.
\end{lemma}
\begin{proof}
The function $G(x)=x^p-x^{1+p}$ is concave. It suffices to check
$x=a$ and $x=\min(z,1/2)$. The first is Lemma \ref{lem:anchor}.
For $z\le1/2$, concavity of $t^{1-p}$ on the positive half-line puts
its graph below the extension to the left of the chord between $1/2$
and $1$. Explicitly,
\[
          (r-1)z^{1-p}\le 1+(r-2)z.
\]
Multiplying by $z^p$ gives the desired bound. For $z\ge1/2$ take
the lower chord of $t^p$ on $[1/2,1]$. It gives
$rL(z)\le2(1-z)$, whence $r F(z)\le1/2$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:pack}]
Call the $k$ items below $a$ small and the remaining $m=r-k$ items
large. If $m=0$, take them all. Otherwise set $R=1-ka>0$.

First process the large items in nonincreasing order of weight. Maintain
a finite distribution of sets, initially concentrated on the empty set.
For a new item of weight $x$, call a set eligible when its weight is
strictly below $D=\max(x,R-x)$. We add the item on a submass of size
$L(x)$ of the eligible sets. A mass can always be split. This leaves
every earlier marginal unchanged. Each resulting set either has load
strictly below $R$ or is a singleton. Indeed if $D=x$ the only
eligible set is empty, since earlier items weigh at least $x$.
If $D=R-x$ the new load is strictly below $R$.

To check eligibility, the first item is immediate. For $m\ge2$ put
$t=\min(x,R/2)$. Then $t\ge a$ since $(k+2)a\le1$. Also
\[
         (m-1)(1-t)\le(r-1)(R-t).
\]
This is equality for $k=0$. Otherwise $(r-1)a\le(1+a)/2\le1-t$,
which gives the comparison after expansion. For each preceding weight
$z\ge x$, Lemma \ref{lem:shape} gives
\[
       (m-1)F(z)\le (R-t)t^p\le D x^p .
\]
The expected previous load is a sum of at most $m-1$ such contributions
$F(z)$. Therefore the mass with load at least $D$ is at most $x^p$.

Finally suppose $k\ge1$. The identity
\[
    (r-1)(1-ka)-m(1-a)=(k-1)(1-ra)\ge0
\]
and Lemma \ref{lem:anchor} at $z=1-ka$ imply $mL(1-ka)\le a^p$.
By convexity of $L(1-ku)$ and concavity of $u^p$, both zero at
$u=0$, this yields
\[
                 mL(1-ku)\le u^p\qquad(0\le u\le a).
\]
For each small weight $u$, add its item wherever the load from large
items alone is strictly below $1-ku$. Each excluded set is a singleton
with weight at least $1-ku\ge R$. The total excluded mass is at most
$mL(1-ku)$. If any small items were added to a set, take the largest
of their weights $u$. They added at most $ku$ to a load strictly
below $1-ku$. With no additions the load was already below one, even
in the singleton case. This proves feasibility and all marginals.
\end{proof}

\section{Graph substitution}

All graphs are finite, simple and nonempty. An independent set is
maximal if no vertex can be added to it. Write $\mathcal I(Q)$ for
the family of these sets, $i(Q)$ for their minimum size and $\tau(Q)$
for the minimum size of a transversal of this family.

A substitution $G=Q[G_1,\ldots,G_s]$ replaces vertex $j$ of $Q$ by
$G_j$. Two distinct modules are joined completely exactly when
their indices are adjacent. We consider graphs generated from vertices
by substitutions of arity at most $r$, with unrestricted depth. This
is the bounded modular width convention of \cite{Dold}. Disjoint unions
and joins of any number of graphs are possible by binary operations.

\begin{proposition}\label{prop:subst}
Put $a_j=i(G_j)$ and $b_j=\tau(G_j)$. Then
\[
 i(G)=\min_{e\in\mathcal I(Q)}a(e),\qquad
 \tau(G)=\min\{b(t): t\ \hbox{meets every member of }\mathcal I(Q)\}.
                                                        \tag{3}
\]
\end{proposition}
\begin{proof}
An independent set in $G$ is maximal exactly when its nonempty
traces are maximal inside their modules and their indices form a
maximal independent set in $Q$. This gives the first formula. For
the second, choose a hitting set of indices and take one minimum
transversal in each selected module. Conversely, given a transversal in
$G$, mark the modules it hits in every internal maximal independent set.
If a member of $\mathcal I(Q)$ avoided the marked indices, one could
choose a disjoint trace in each of its modules and obtain a missed
maximal independent set of $G$. The marked indices thus give a
transversal of cost at most the original size.
\end{proof}

\begin{theorem}\label{thm:graphs}
For a graph of order $N$ and modular width at most $r\ge2$,
\[
       \tau(G)i(G)^{d_r}\le N,\qquad i(G)\tau(G)^{d_r}\le N.
\]
In particular, $i(G)\ge cN$ implies $\tau(G)\le c^{-1/d_r}$.
\end{theorem}
\begin{proof}
In any partition of the quotient indices, the first part contains a
member of $\mathcal I(Q)$ or its complement meets them all. Thus (3)
gives (1) with $I=i(G)$ and $T=\tau(G)$. Pad with zero coordinates
if $s<r$. Both bounds follow by applying (2), using induction in
each module, and summing their orders. A single vertex gives equality.
\end{proof}

Since $1/d_r\sim r\log 2$, the conclusion remains $N^{o(1)}$ for
fixed $c>0$ and $r=o(\log N)$. The same proof applies to hitting all
\emph{maximum} independent sets with $i$ replaced by $\alpha$ and
$\tau$ by the corresponding transversal number. For that argument use
as supports precisely the independent sets of the quotient maximizing
$\sum_{j\in e}\alpha(G_j)$. Each possible trace on such a support is
a maximum independent set of its module, and the two constructions
for the second formula of (3) still apply.

\section{How much do graphs improve the powers?}

Let $P_r$ and $Q_r$ be the largest exponents for which
$\tau i^{P_r}\le N$ and $i\tau^{Q_r}\le N$, respectively, hold on the
whole class. They are at most one by the empty-edge and complete
graphs, and at least $d_r$ by Theorem \ref{thm:graphs}.

\begin{theorem}\label{thm:finite}
With the exact finite checks in Section \ref{sec:check},
\[
\begin{array}{c|cc}
 r & P_r & Q_r\\ \hline
 2,3,4 & 1 & 1\\
 5 & \log_2(5/3) & \log_3(5/2)\\
 6,7 & \log_2(3/2)&\log_2(3/2)\\
 8,9 & \log_2(3/2)&\log_2(4/3)
\end{array}
\]
Moreover $P_r\sim d_r$ and $d_r\le Q_r\le d_{\lfloor r/2\rfloor}$ for
$r\ge6$.
\end{theorem}

\paragraph{The cycle.}
Every maximal independent set of $C_5$ is a pair, and these pairs
themselves form a cycle. Thus $i=2$ and $\tau=3$. Substituting the
previous graph at all five vertices, starting from one vertex, gives
$(N,i,\tau)=(5^l,2^l,3^l)$ at level $l$. This gives both upper bounds
at width five.

\paragraph{A split graph and the importance of the module costs.}
For $s\ge3$ take $s$ independent centers and $s$ mutually adjacent
satellites. Satellite $j$ is joined to center $j$ alone among the
centers. The maximal independent sets are all centers, or one
satellite and all centers except its neighbor. The minimal
transversals are two centers or a center together with its satellite.

For $s=3$ this is the six-vertex graph with graph6 code
\texttt{E@dW}. In its given labeling the four supports are
$012,013,124,025$. Replacing each center by an edgeless graph of
order $L$ and leaving the satellites unchanged gives
$N=3L+3$, $i=2L+1$, $\tau=2$. The ratio $\tau i/N$ rises from
$1$ to a limit of $4/3$. Also $(1/2,1/2,1/2,0,0,0)$ covers these
supports fractionally. Its powered coordinates cannot dominate a
mixture of transversals for any exponent above $\log_2(3/2)$.
A fractional obstruction alone would not prove the corresponding
bound on the graph class.

For the graph bound, start with one vertex. At every center put a
copy of the previous graph. At every satellite put a clique of order
$T$, the previous transversal number. Writing $I$ for the previous
minimum size, (3) now gives
\[
           N'=s(N+T),\quad I'=(s-1)I+1,\quad T'=2T.
\]
Indeed every module has transversal cost $T$, and the satellite
cliques have minimum size one. Thus $N_l=\Theta_s(s^l)$,
$I_l=\Theta_s((s-1)^l)$ and $T_l=2^l$. With $s=3$ we obtain
$P_6,Q_6\le\log_2(3/2)$. In general $Q_{2s}\le d_s$.
The exponents are nonincreasing in the width, giving all remaining
finite upper bounds.

\paragraph{Coding all pairs with few extra vertices.}
Fix $s\ge3$, and put $b=\lceil\log_2 s\rceil$. We construct a
quotient with $s$ independent centers and $h\le4b^2$ other vertices.
Every maximal independent set will contain at least two centers,
and each pair will occur as the exact set of centers of some such set.

Give the centers distinct $b$-bit names, for instance the numbers
$0,\ldots,s-1$. For each bit form a branch with two nonempty sides
according to that bit. Join every two distinct branches completely
on their auxiliary vertices. Independently on each side assign the
centers of that side the leaves of a full binary tree of depth at
most $b$, with left and right edges labeled zero and one. Such a
tree exists by splitting the list into nearly equal halves recursively.
The path to a leaf is a prefix specifying that center.

For a fixed branch and side introduce $b$ disjoint edges, one per
position, whose ends are labeled zero and one. Add no other edges
among the auxiliaries of this branch. Join an end to a center of
its side precisely if the prefix specifies the opposite bit in that
position. In particular no unspecified trailing bit forbids a choice.

An independent selection of auxiliaries is confined to one branch
and fixes some bits on each side. Complete those bits arbitrarily.
Each completion follows a path to a leaf, so at least one center on
each side is compatible. Maximality includes every compatible center.
If there is no auxiliary, maximality includes all centers. Conversely,
for a specified pair choose a bit separating it and use its branch.
On each side fix every position by a word extending the desired
prefix. Exactly the two specified centers remain compatible. With
these centers the set is maximal, since all other branches are
blocked and every selector edge has one end chosen.

Substitute as before at the centers but put a clique of order
$(s-1)T$ at each auxiliary. A transversal using only centers must
meet every pair, and $s-1$ centers suffice. Any auxiliary already
costs $(s-1)T$. Consequently
\[
       T'=(s-1)T,\qquad I'\ge 2I,\qquad N'=sN+h(s-1)T .
\]
Starting at one vertex gives $N_l=O_s(s^l)$ by the geometric series.
It follows that $P_r\le d_s$ whenever $r\ge s+4\lceil\log_2 s\rceil^2$.
We can take $s=r-O((\log r)^2)$, proving the assertion on $P_r$.

\section{Certifying the finite lower bounds}\label{sec:check}

Let $H=\mathcal I(Q)$ and let $B$ consist of its inclusion-minimal
transversals. The minimal transversals of $B$ are exactly $H$. Indeed,
a set contains an edge of $H$ if and only if its complement contains
no member of $B$. Denote by $C(H)$ the polyhedron of nonnegative
fractional covers of $H$.

With $a,b,I,T$ as in (3), $x=a/I$ is in $C(H)$ and $y=b/T$ is in
$C(B)$. For the two entries $p,q$ in a row of Theorem \ref{thm:finite}
we need
\[
              \sum_j x_j^p y_j\ge1,\qquad
              \sum_j x_j y_j^q\ge1.                        \tag{4}
\]
These give the two induction steps as before. It suffices to check
vertices of both polyhedra. Each point dominates a convex combination
of vertices, since the recession cone is the nonnegative orthant.
The expressions are increasing and separately concave for exponents
in $(0,1]$. Integral vertices are transversal indicators and satisfy
(4) whenever the powered vector is integral. Smaller arities retain
their guarantees at smaller exponents since vertex coordinates are
in $[0,1]$.

\paragraph{Smallest obstruction.}
Through order four there are no fractional vertices on either side.
At order five the only exception is the cycle, with one fractional
vertex on each side, respectively all halves and all thirds. At the
stated exponents these become all $3/5$ and all $2/5$, respectively.
The first is the average of the five minimum transversals and the
second the average of the five support pairs. A separate rational
enumeration also finds that adding $\sum x_j\ge3$ to the fractional
cover constraints of this cycle in the unit cube leaves exactly eleven
vertices, all integral.

\paragraph{Rational certificates.}
For $p=\log_2(3/2)$ a piecewise linear lower bound for $t^p$ on
$[0,1]$ is
\[
        f(t)=\min\{3t/2,\ t+1/6,\ (1+2t)/3\}.
\]
This interpolates the endpoints and the values $1/2$ at $1/3$ and
$2/3$ at $1/2$. The first interior bound follows from $p\le3/5$ and
$3^3\le2^5$. For $q=\log_2(4/3)$ use
$g(t)=\min\{3t/2,(1+t)/2\}$, with value $3/4$ at $1/2$.
Concavity proves both comparisons.

The table counts graph isomorphism classes and fractional vertices
summed over one labeled representative per class, without dividing
vertices by automorphisms. A graph is extended by a new vertex with
every neighborhood. Refinement by neighbor counts followed by
minimization of the full adjacency word within cells identifies
isomorphic children. Swapping two twins gives the same word, so
only one such next choice is needed. Every graph has a parent by
deletion.
\[
\begin{array}{c|r|rr}
 |V(Q)|&\text{graphs}& C(H)& C(B)\\ \hline
 1&1&0&0\\
 2&2&0&0\\
 3&4&0&0\\
 4&11&0&0\\
 5&34&1&1\\
 6&156&9&9\\
 7&1\,044&178&176\\
 8&12\,346&5\,289&5\,621\\
 9&274\,668&297\,961&330\,191
\end{array}
\]

\paragraph{Two checks.}
The first algorithm chooses the positive support of a vertex,
intersects the edges with it and discards infeasible supports.
Projected singleton edges force coordinates equal to one. Conversely
a positive coordinate at least one must be in a tight row and that
row can contain no other positive coordinate, so these account for
all such coordinates. Remove the edges already hit, repetitions
and supersets. On $l$ remaining coordinates every vertex must have
$l$ independent tight rows. Enumerate all such row choices, solve
by fraction-free elimination, check the other inequalities and retain
distinct strictly fractional solutions. For each reduced point a
search constructs a multiset of integral covers with average
coordinates at most the chosen lower bounds. A coarser chord through
$1/2$ can be tried first. Every accepted multiset is checked by
counting hits and coordinate loads. At order nine the bounded search
leaves sixteen distinct reduced points on the $H$ side. For those we
instead enumerate the vertices for the blocker of the reduced family
by the same active-row method and check their scalar products directly.
This suffices because a nonnegative vector dominates a mixture of
covers exactly when its product with every fractional cover of the
blocker is at least one. Indeed, for a separating nonnegative cost
vector divide by the minimum cost of a cover to obtain such a
fractional cover. The converse follows by averaging.
Restore forced ones to lift the covers back to the original family.

The second algorithm only needs extensions in which the new vertex
has minimum degree, since such a vertex can always be deleted. It
uses integers and intersects the nonnegative cone on $(d,u)$ with $\sum_{i\in e}u_i\ge d$ one edge at a time.
Each cut retains feasible rays and introduces an intersection on
every adjacent pair strictly straddling the cut. Two rays are adjacent
exactly when their common tight constraints cut out a face containing
no third extreme ray. A common face of dimension two requires at
least $|V(Q)|-1$ tight rows. Keep primitive integer generators and
set $x=u/d$ for rays with $d>0$. Apply this separately to $H$ and $B$.
For each fractional vertex check the dot product with every opposite
vertex directly using the appropriate chord. The two vertex counts
agree at every order. All comparisons use integers or rational numbers.
This completes the finite part of Theorem \ref{thm:finite}.

\section{Scope and reproducibility}

The \href{https://github.com/sarveshkapre/discoveries/tree/8bfe58d0686a1b75b893f904f10e0abe272de29b/solves/erdos611-modular-width}{proof package} includes sixteen Lean modules.
\texttt{SharpTransfer} proves the finite packing result, the partition
inequality and its optimality. \texttt{PowerTree} verifies both
inductive bounds for trees satisfying the partition hypothesis and
the obstruction for packing. The identification with graphs in (3),
the extremal graph constructions and the finite polyhedral census are
separate mathematical arguments and computations. The package also
checks eighteen graph certificates of orders five through sixteen,
including all minimum clique transversals and matching fractional
primal and dual values. These examples are supplementary.

The earlier project considered existence of an exponent for each
fixed width, the cycle computation and the six-vertex obstruction.
This revision develops the sharp packing argument and extends the
finite analysis. OpenAI Codex assisted with discovery, proof
development, formalization, computation and drafting. This is an
author preprint. The computational checks do not establish priority.


\begin{thebibliography}{9}
\bibitem{CH}
J. Cooper and I. Hollars.
\href{https://arxiv.org/abs/2607.15486}{Hitting all maximal independent sets
in $c$-hollow graphs}. arXiv 2607.15486, 2026.
\bibitem{Dold}
C. Davis.
\href{https://itsdavis.com/solved-conjectures/docs/bollobas-erdos-tuza-research/}{Earlier
transversal bounds for the Bollob\'as--Erd\H os--Tuza conjecture}.
Section on bounded modular width. Accessed December 15, 2026.
\bibitem{Dnew}
C. Davis.
\href{https://itsdavis.com/solved-conjectures/results/erdos-611-clique-transversals/linear-transversals/}{Linear
transversals for graphs with no small maximal independent set}.
Online manuscript, accessed December 15, 2026.
\end{thebibliography}
\end{document}